\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=10pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{RGB}{19,65,89}
\usepackage[colorlinks,allcolors=ink,pdftitle={Sharp algebraic degree of uniform stability radii for two-point schedules},pdfauthor={Atsuo Sadahiro}]{hyperref}
\newtheorem{thm}{Theorem}\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\begin{document}
\thispagestyle{plain}
\noindent{\color{ink}\small QSPACE-DUALITY-P1 \quad / \quad v1 \hfill 31 December 2026}
\par\medskip\hrule\bigskip
{\LARGE\bfseries\color{ink}Sharp algebraic degree of uniform stability\\[3pt] radii for two-point schedules\par}
\medskip
{\large Atsuo Sadahiro\par}
\medskip
\noindent\textbf{Abstract.}
How complicated can the largest simultaneous intercept error be if one prescribed two-point schedule must remain uniquely optimal at every mean? We study a fractional objective whose numerator subtracts the norms of mixed error vectors from a linear payoff. For rational data with strict support, slopes affine in the labels and no vanishing mixed blocks on the proposed edges, the maximum algebraic degree over $\mathbb Q$ of the radius capped at the positivity limit is
\[
                       2^n\max\{1,3d-2\}.
\]
Here $n$ counts blocks and $d$ is the largest number of distinct squared-length profiles on an edge, up to positive scaling and restricted to varying directions. Three rows with planar blocks attain the bound. The proof counts signed stationary branches, recovers the stationary field by differentiating the critical value in the input parameters, and specializes to rational data. We also give a common projection criterion for vanishing blocks and a quadratic degree bound for scalar blocks. Explicit certificates include a degree-416 radius and a ten-label schedule with 1,944 blocks.
\section{Why a two-point rule needs a proof}
Suppose a measurement $(x,y)$ satisfies a family of inequalities with shared unknown errors. Mixing the inequalities before bounding those errors preserves cancellation. The resulting half-plane can be farther from the origin than the half-planes obtained by simply averaging the individual intercepts. If each certificate also has a cost, a prescribed average cost leads to a family of nonlinear optimization problems.

One might try to solve these problems by drawing chords through the individual values. The extreme-point theory for moment constraints \cite{winkler} explains why two rows suffice for a linear payoff with one prescribed mean. Here a three-row example shows the obstruction. Give indices $0,1,2$ a common intercept 2, zero slopes and one scalar penalty with entries $1,-1,1$. At mean 1 the weights are $(t,1-2t,t)$, $0\le t\le1/2$. The payoff $2-|4t-1|$ has a unique maximizer with all three weights positive. All singleton values are 1.

We instead project each penalty at a candidate mixture. This gives a supporting-line test whose coefficients depend on the proposed optimizer itself. Tracking that dependence under intercept perturbations is essential for a uniform sensitivity bound.
\newpage
\section*{Main result and related work}
\paragraph{Which number is being measured?}
For a fixed schedule, let $R_{\rm tr}$ denote the largest uniform box radius for simultaneous errors in all intercepts, capped at the positivity limit. For a real algebraic number $v$, write $\deg_{\mathbb Q}v=[\mathbb Q(v):\mathbb Q]$. In the rational, nonvanishing case with slopes affine in the labels and strict support, Theorem~\ref{all} gives
\[
 \max_{\text{data with }n,d}\deg_{\mathbb Q} R_{\rm tr}
       =2^n\max\{1,3d-2\}.
\]
Here $n$ counts error blocks. Along each proposed edge retain the blocks whose directions change, and identify squared lengths that are positive scalar multiples. The largest number of classes on one edge is $d$. Even for the same three labels, three rotating blocks can attain degrees 8, 32 or 56 as $d$ increases from one to three. A given data set may have a much smaller degree.

\paragraph{Algebraic optimization.}
Nie and Ranestad \cite{nie} study the degree of optimizer coordinates for polynomial optimization, including second-order cone programs. Rostalski and Sturmfels \cite[Eq.~(3.2)]{rost} describe the degree in the optimal-value variable for linear optimization over an algebraic variety. Here the input to the outer minimum is a family of projected support gaps. We seek the largest arithmetic degree of the actual real radius for rational input. A count of complex stationary points alone leaves open whether distinct points give distinct values, whether the active branch is real and whether the positivity cap is active.

\paragraph{Signed radicals.}
Nie, Parrilo and Sturmfels \cite[Section~2]{ellipse} use a product over signs and a field argument for the defining polynomial of a $k$-ellipse. We use the related sign action on the derivative of a sum of affine numerators divided by square roots. Global reversal preserves stationarity. Repeated profiles can also add constant square roots to the coefficient field. The derivative of the critical value with respect to the input parameters recovers both kinds of information, as shown in Section~\ref{general}.

\paragraph{Reading the proof.}
Sections 2--4 give the optimization model and the radius formula. Sections~\ref{planar}--\ref{general} prove the degree result. A pole count checks the stationary degree. Sections~\ref{singular}--\ref{decision} treat zero blocks and ties. The ten-label test follows in Section~\ref{data}. Appendices~\ref{repeat}--\ref{five} give explicit degree certificates. The proof of Theorem~\ref{all} is independent of those computations.
\newpage
\section{From shared errors to projected scores}
Let $i=0,\ldots,N$ have labels $x_0<\cdots<x_N$, intercepts $\beta_i$, slopes $s_i$, and vectors $v_{ik}\in\R^{d_k}$ in finitely many blocks. Let $w_k(q)\ge0$ be affine on $0\le q\le1$. For a probability vector $p$ put
\begin{align*}
s_p&=\sum_i p_i s_i,\quad n_p=\sqrt{1+s_p^2},\quad V_{pk}=\sum_i p_i v_{ik},\\
T_q(p)&=\beta^\top p-\sum_k w_k(q)\norm{V_{pk}}_2,\qquad
D_q(p)=T_q(p)/n_p .
\end{align*}
We maximize $D_q$ on $P_m=\{p\ge0:\mathbf1^\top p=1,\ x^\top p=m\}$.
Assume $\tau=\min_{0\le i\le N,\,q\in\{0,1\}}T_q(e_i)>0$. Concavity in $p$ and affinity in $q$ imply $T_q(p)\ge\tau$.

For example, if $X+s_iY\ge\beta_i+\sum_k\ip{v_{ik}}{z_k}$ for common errors $\norm{z_k}\le w_k(q)$, multiplication by $p_i$ and summation give $X+s_pY\ge T_q(p)$. Thus $\sqrt{X^2+Y^2}\ge D_q(p)$. The bound has an exact geometric meaning. Let $K_m$ be the intersection of these half-planes for $p\in P_m$, at fixed $q$. Then
\begin{equation}
 \min_{(X,Y)\in K_m}\sqrt{X^2+Y^2}=\max_{p\in P_m}D_q(p). \label{distance}
\end{equation}
Indeed, take a maximizer $p$ by compactness and put $D=D_q(p)$. For $r\in P_m$ and $p_t=(1-t)p+tr$,
\[
 (1-t)T_q(p)+tT_q(r)\le T_q(p_t)\le Dn_{p_t}.
\]
Subtract equality at zero, divide by $t>0$ and take the right limit. This gives $T_q(r)\le D(1+s_p s_r)/n_p$. Thus $D(1,s_p)/n_p$ lies in every half-plane and has length $D$. This argument allows vanishing blocks. A physical model may impose further restrictions beyond $K_m$.

\subsection*{The comparison inequality}
Fix $p$ and $q$. Take $u_k=V_{pk}/\norm{V_{pk}}$ at nonzero blocks and any vector in the closed unit ball otherwise. Define
\begin{equation}
 y_p=\frac{T_q(p)s_p}{1+s_p^2},\qquad
 h_i=\beta_i-\sum_k w_k(q)\ip{u_k}{v_{ik}}-s_i y_p . \label{scores}
\end{equation}
For any probability vector $r$, projection of each norm gives an upper bound on $T_q(r)$. Also $n_r\ge (1+s_p s_r)/n_p$. Multiplication of the latter inequality by the positive $D_q(p)$ and subtraction give
\begin{equation}
 n_r\bigl(D_q(r)-D_q(p)\bigr)
 \le h^\top r-\frac{D_q(p)}{n_p}=h^\top(r-p). \label{compare}
\end{equation}
The last identity uses $h^\top p=T_q(p)/(1+s_p^2)$. At smooth points $\nabla D_q(p)=h/n_p$.

This is the fixed-value subtraction used in fractional programming \cite{dink}. Our question concerns one policy across all means, as in parametric optimization \cite{gal}. Here the linear scores vary with the policy. We keep that dependence explicit in both the optimality and perturbation tests.
\newpage
\section{An exact test on the proposed edges}
Choose a chain $0=i_0<\cdots<i_L=N$. On each successive pair $a,b$ prescribe $p(t)=(1-t)e_a+t e_b$ at mean $m=(1-t)x_a+t x_b$ for $0\le t\le1$. Write $\Delta=x_b-x_a$. For $j\notin\{a,b\}$ set
\[
 c=(x_b-x_j)e_a+(x_j-x_a)e_b-\Delta e_j,\qquad
 G_{abj}(t,q)=c^\top h(p(t),q).
\]
The sign is important for labels outside the interval. The formula uses the extrapolated line there. Assume $V_{p(t)k}\ne0$ on each closed proposed edge for each block with nonzero weight somewhere. Identically unweighted blocks can be discarded.

\begin{thm}[Uniform support test]\label{test}
The schedule maximizes $D_q$ at every mean and every $q$ if and only if
$G_{abj}(t,q)\ge0$ for every proposed edge, every outside index $j$ (meaning $j\ne a,b$), $0\le t\le1$ and $q=0,1$. If all these gaps are strictly positive, the maximizer is unique. On an edge with at least one outside index and minimum tested gap $g\ge0$, put $n_*=\max_i n_{e_i}$. Every $r\in P_m$ satisfies
\begin{equation}
 D_q(p)-D_q(r)\ \ge\ \frac{g}{\Delta n_*}
 \sum_{j\ne a,b} r_j . \label{loss}
\end{equation}
\end{thm}
\begin{proof}
At fixed $t$ the score is affine in $q$. For any feasible $r$ the mass and mean equations give the identity
\[
 h^\top(p-r)=\Delta^{-1}\sum_{j\ne a,b}r_jG_{abj}.
\]
Use \eqref{compare} and $n_r\le n_*$ for sufficiency and \eqref{loss}. If $r$ uses only $a,b$, the two equations fix $r=p$. For necessity take $0<t<1$. Both edge weights are positive, so $p-\epsilon c$ is feasible for all sufficiently small $\epsilon>0$, even when $x_j$ lies outside $[x_a,x_b]$. Its directional derivative is $-G_{abj}/n_p$. Optimality forces this to be nonpositive. Continuity along the edge supplies the endpoints.
\end{proof}

For $g>0$, the estimate is a quantitative sharpness statement in the sense of \cite{burke}. Indeed $p-r=\sum_{j\ne a,b}r_j c_{abj}/\Delta$, so the right-hand side of \eqref{loss} also bounds $g\norm{p-r}_1/(n_*\max_j\norm{c_{abj}}_1)$ from above. A zero gap alone need not imply nonuniqueness. Without nonvanishing, the sufficient direction still holds for any admissible choice of projections satisfying the tests.

\paragraph{Why the sign of the margin matters.}
If $g<0$, replacing $n_r$ by $n_*$ in the loss estimate can fail. For labels $0,1,2$, use intercepts $(3,4,3)$, slopes $(1,0,1)$ and a single unit-weight scalar block equal to 1 on every row. On the proposed outer edge the score vector is $(1,3,1)$, so $g=-4$. At mean 1, the outer mixture has payoff $\sqrt2$ and the middle row has payoff 3. The difference $\sqrt2-3$ is strictly less than $-4/(2\sqrt2)$. The support test correctly rejects this edge.
\newpage
\section{How much intercept error changes the policy?}
Perturb $\beta$ to $\beta+z$ with $\norm z_\infty<\tau$, keeping the remaining data fixed. We seek the largest open box, truncated at $\tau$, on which the prescribed schedule is always uniquely optimal. This simultaneous-error question is related to tolerance analysis for linear programs \cite{wendell}. A change in intercepts also moves $y_p$ in \eqref{scores}, so the raw chord coefficients alone do not give the perturbation norm.

\begin{thm}[Uniform policy radius]\label{radius}
Under the strict hypotheses of Theorem~\ref{test}, define
\[
 B_{abj}(t)=c-\frac{s_p}{1+s_p^2}(c^\top s)p,\qquad
 R=\min_{ab,j,\,t\in[0,1],\,q\in\{0,1\}}
 \frac{G_{abj}(t,q)}{\norm{B_{abj}(t)}_1}.
\]
With an empty minimum interpreted as infinity, the truncated radius equals $\min(\tau,R)$. If $R<\tau$, then for every $R<r<\tau$ some perturbation of norm less than $r$ makes the schedule suboptimal at some mean.
\end{thm}
\begin{proof}
For fixed $p$ the vectors $u_k$ do not change. The perturbation of $T_q(p)$ is $p^\top z$. Substitution in \eqref{scores} shows that the gap changes by exactly $B_{abj}(t)^\top z$. Its coefficient at $j$ is $-\Delta$, so the denominator never vanishes. Compactness gives a positive minimum for nonempty tests. Every perturbation strictly below both thresholds keeps all gaps positive and preserves positivity. Conversely take a minimizing test and $R<r'<r$. Choosing $z_i=-r'\operatorname{sign}(B_i)$ makes that gap negative. If the minimum occurs at an endpoint, the same fixed perturbation gives a negative gap just inside the edge by continuity. The necessity argument in Theorem~\ref{test} now gives a feasible improvement.
\end{proof}

For computation a lower enclosure $g_{abj}$ of $G_{abj}$ on the whole edge suffices. Since $|s_p|/(1+s_p^2)\le1/2$ and $\norm p_1=1$,
\begin{equation}
 R\ge\min_{ab,j}\frac{g_{abj}}{\norm c_1+|c^\top s|/2}
 \quad\text{if all }g_{abj}>0 . \label{safe}
\end{equation}
Cancellation in $c^\top s$ matters for nearly parallel normals. For an upper bound one can instead exhibit a single competing feasible mixture. Section~\ref{data} uses a midpoint comparison. Neither bound requires resolving the status of ties at radius $R$.

\subsection*{Why the entire interval matters}
When $j$ is outside $[a,b]$, the perturbation direction $-c$ may be infeasible at the endpoint itself. Testing only the singleton means can miss a failing direction. The limit argument above transfers strict failure at an endpoint to nearby interior means. It does not require a feasible step of uniform size as the endpoint is approached.
\newpage
\section{Three rows with unbounded algebraic degree}\label{planar}
Planar blocks already permit exponential growth of the radius degree. The next construction uses only three labels, zero slopes and a single proposed edge. The number of blocks is the growing parameter. Nie and Ranestad \cite{nie} study algebraic degrees of optimizers, including second-order cone programs. Here we compute the degree of a uniform policy radius for explicit rational data. The construction makes no claim about running time as a function of input bit length.

\begin{thm}[Planar separation]\label{degree}
For every integer $n\ge1$ there are rational data with $n$ planar blocks for which the uniform intercept radius has degree exactly $2^n$ over $\mathbb Q$. The mixed vectors are nonzero everywhere on the proposed edge.
\end{thm}
\begin{proof}
Use labels $0,1,2$ and the edge $0,2$. For each $k$ choose an integer vector $d_k=(1,l_k)$, and let $w_k^\perp=(-l_k,1)$ be its quarter turn. Block weights are constantly one. Set
\[
 v_{0k}=d_k-w_k^\perp,\qquad v_{1k}=0,\qquad
 v_{2k}=d_k+w_k^\perp,\qquad S=\sum_k\sqrt{1+l_k^2}.
\]
Choose an integer $B>S$ and intercepts $(2B,B,2B)$. The positivity cap is $\min(B,2B-\sqrt{2}S)>B/2$. For $p=(1-t,0,t)$ the block direction is that of $d_k+(2t-1)w_k^\perp$. The gap for row 1 divided by the label span 2, under intercept errors $z$, is
\begin{equation}
 B+(z_0+z_2)/2-z_1-\frac{S}{\sqrt{1+(2t-1)^2}} . \label{planargap}
\end{equation}
Indeed, the endpoint average of each block is $d_k$ and all slopes vanish. For a box of radius $r$ the minimum is $B-2r-S$, attained at $t=1/2$ with errors $(-r,r,-r)$. Thus $R=(B-S)/2<\tau$ by Theorem~\ref{test}.

Take $l_1=1$ and $l_k=\prod_{i<k}(1+l_i^2)$ thereafter. The integers $1+l_k^2$ are pairwise coprime and lie strictly between consecutive squares. Their square classes are independent since every nonempty product contains a prime to odd order. Adjoining the roots therefore gives all independent sign changes. To see this inductively, the products of the preceding roots form a basis with distinct sign characters. A nonzero element whose square is rational is a simultaneous eigenvector for every sign change, hence a rational multiple of one basis product. The next radical cannot belong to that field by square-class independence. Each extension doubles the degree and both signs are available. The $2^n$ signed sums are distinct by the basis property, proving the degree claim for $S$ and $R$.
\end{proof}
\newpage
\section{Degree bounds from the shapes of the block norms}\label{shapes}
Suppose the data are rational, $n\ge1$ blocks are present, and every mixed block is nonzero on each closed proposed edge. Assume also that
\[
 s_i=s_{\rm base}+\kappa x_i
\]
for fixed rational constants. This includes zero slopes. The denominator is now fixed on every mean slice. Assume strict support as in Theorem~\ref{radius}. Write $Q_k(t)=\norm{V_{p(t)k}}^2$. Count proportional quadratics only once, using positive rational proportionality. Ignore blocks whose directions are constant on the edge. Let $d$ be the maximum such count over the edges.

\begin{thm}[Degree bound by shape count]\label{upper}
Under these assumptions the truncated radius has degree over $\mathbb Q$ at most
\[
 2^n\max\{1,3d-2\}.
\]
\end{thm}

\begin{proof}
Since $c^\top s=0$, Theorem~\ref{radius} has $B_{abj}=c$. A test at an endpoint of an edge has degree at most $2^n$ since it uses only $n$ square roots of rational numbers. The same is true of the cap $\tau$. A finite minimum selects one number, so these degrees need not be multiplied across tests.

Fix an edge, an entrant and an endpoint of $q$. A varying direction has a positive definite quadratic squared length: the constant and linear coefficient vectors of the affine block are linearly independent. A constant direction can be obtained by normalizing a rational endpoint vector. It contributes only a constant to the gap. Group the other blocks by proportionality of their squared lengths. After division by $\norm c_1$, the function to minimize has the form
\begin{equation}
 f(t)=b+\sum_{i=1}^{m}\frac{a_i+b_i t}{\sqrt{Q_i(t)}}. \label{shapeform}
\end{equation}
Here $m\le d$ counts the surviving groups, and the coefficients lie in a real field $K$ of degree at most $2^{n-m}$ over $\mathbb Q$. Indeed each group needs one square root of a rational ratio for each member beyond its first. Each constant direction costs at most one further square root. Discarding a zero numerator can only weaken the degree estimate. The $Q_i$ are rational quadratics with pairwise disjoint complex roots. For $m=0$ there is nothing to prove.
\newpage
Differentiating cancels the quadratic term in each numerator, giving
\[
 f'(t)=\sum_{i=1}^m L_i(t)/Q_i(t)^{3/2},\qquad
 L_i=b_i Q_i-(a_i+b_it)Q_i'/2 .
\]
Each $L_i$ is nonzero and at most linear: a nonzero affine numerator cannot be a constant multiple of the square root of a positive definite quadratic.

Put $y_i^2=Q_i(t)$. For each sign vector with $\epsilon_1=1$, set
\[
 E_\epsilon=\sum_{i=1}^{m}\epsilon_i L_i\prod_{j\ne i}y_j^3,
 \qquad P(t)=\prod_{\epsilon_1=1}E_\epsilon .
\]
The product belongs to $K[t]$. Flipping $y_1$ permutes the factors. Flipping another $y_j$ permutes them up to a common minus sign, harmless since the number of factors is even when $m>1$. For $m=1$ the product is $L_1$. Counting $y_i$ as degree one gives
\[
 \deg P\le (3m-2)2^{m-1}.
\]
No factor is identically zero. At a complex root of $Q_i$, only the $i$th term survives and $L_i$ does not vanish there, since it is real affine and the root is nonreal.

\paragraph{Counting values over a repeated root.}
Let $t_*$ be an interior minimizer. Then $P(t_*)=0$. Every embedding of the field generated over $K$ by $t_*$ and its radicals sends $t_*$ to a root $z$ of $P$ with all $Q_i(z)\ne0$. Fix analytic square roots near $z$. Each image of the radical tuple selects signs, and stationarity forces the corresponding factor to vanish, after a possible simultaneous sign reversal. If $z$ has multiplicity $h$ in $P$, at most $h$ normalized factors vanish there, since each contributes at least one to the local order. Including the simultaneous reversal gives at most $2h$ possible values of \eqref{shapeform} over $z$. Every embedding of the value field extends to this finite extension. Summing over roots bounds the degree over $K$ by $2\deg P$. Multiplying by $[K:\mathbb Q]$ gives $(3m-2)2^n$.

Since $m\le d$, the interior bound and the endpoint and cap bounds prove the claim. In particular, $m=0$ leaves only constants in a field of degree at most $2^n$.
\end{proof}
\newpage
\section{Sharpness for every shape count}\label{general}
\begin{thm}[Exact degree for all block and shape counts]\label{all}
Under the assumptions of Theorem~\ref{upper}, for every $n\ge1$ and $0\le d\le n$ the maximum degree over $\mathbb Q$ of the truncated radius is
\[
                    2^n\max\{1,3d-2\}.
\]
Three rows, planar blocks, zero slopes and unit weights suffice. For $d\ge1$ one may require every block direction to vary on the proposed edge.
\end{thm}
The upper bound is Theorem~\ref{upper}. Throughout this proof $R_{\rm tr}$ means the capped radius of Theorem~\ref{radius}. For $d=0$ take both outer entries equal to $d_k$ in Section~\ref{planar}. The cap is $B$, the gap is $B-S$, and the radius $(B-S)/2$ has degree $2^n$. We give a separate existence argument for $d\ge1$. It explains why passing from the critical point to the critical value does not lose degree in a suitable family.

\paragraph{A rational family.}
Use labels $0,1,2$ and interpolate the outer rows with weights $1-t,t$. Set $u=t-1/2$, $r_i=i+1$, $Q_i=r_i^2+u^2$ and $y_i^2=Q_i$ for $1\le i\le d$. The real branch takes $y_i>0$. Specify a block by its outer mixture $v(u)$ and its endpoint average minus its middle entry $w$. Its contribution to the projected cost is $\langle v,w\rangle/\|v\|$. Take
\[
 v_i=(r_i,u),\qquad w_i=(a_i/r_i,b_i).
\]
For $m=n-d$ choose $D_j=1+l_j^2$ pairwise coprime with $l_j$ positive integers, each a multiple of all previous $D$'s. None is a square. Write $\lambda_j=\sqrt{D_j}$ and use the extra blocks
\[
 v_{d+j}=(r_1-l_j u,l_j r_1+u),\qquad
 w_{d+j}=(c_j/r_1)(1,l_j).
\]
Their squared lengths are $D_j Q_1$. All directions vary, and rational parameters give rational rows. The cost is
\[
 F=\sum_{i=1}^d\frac{A_i+b_i u}{y_i},\qquad
 A_1=a_1+\sum_j c_j\lambda_j,\qquad A_i=a_i\ (i>1).
\]
Let $L=\mathbb Q(\lambda_1,\ldots,\lambda_m)$. Independence of the square classes gives $[L:\mathbb Q]=2^m$, including $L=\mathbb Q$ for $m=0$.

\newpage
\subsection*{The generic stationary field}
Work first over $K=L(a_1,\ldots,a_d,b_2,\ldots,b_d,c_1,\ldots,c_m)$ in independent variables. Let $u$ be transcendental over $K$ and $T=K(u,y_1,\ldots,y_d)$. The quadratics have disjoint simple roots, so no nonempty product is a square even over $\overline K(u)$. Thus all $2^d$ independent sign changes act over $K(u)$.

Solve the stationary equation for the missing coefficient:
\[
 b_1=\frac{1}{r_1^2}\left(A_1u-
        \sum_{i=2}^d (b_i r_i^2-A_i u)\frac{y_1^3}{y_i^3}\right).
\]
Over $K(u)$ its stabilizer consists of the simultaneous reversal and the identity. Indeed the ratios have distinct nontrivial sign characters and nonzero coefficients, so their terms are linearly independent. For $d=1$ the empty sum gives the same stabilizer. Hence $[T:K(u,b_1)]=2$.

\paragraph{Irreducibility in the edge coordinate.}
Use the product $P$ in the proof of Theorem~\ref{upper} with $L_i=b_i r_i^2-A_i u$, replacing $b_1$ by an indeterminate $Z$. Write $h=2^{d-1}$. Over $K(u)$ the $h$ linear factors in $Z$ give exactly the distinct conjugates just counted, so $P(u,Z)$ is irreducible there up to a unit. Its leading coefficient in $Z$ is
\[
 r_1^{2h}\prod_{i>1}y_i^{3h}.
\]
This is a polynomial in $u$ (the product is empty for $d=1$). Any content in $K[u]$ would have a root at a zero of some $Q_i$ with $i>1$. At such a zero only the $i$th term of each factor survives and is nonzero. Thus $P$ is primitive. Gauss's lemma gives irreducibility in $K[u,Z]$.

Each factor has order $3d-2$ in $u$ at infinity, taking $y_i/u\to1$. Its leading coefficient is a signed sum of the $-A_i$, nonzero by independence of the $a_i$. Hence $\deg_u P=(3d-2)h$. In particular $b_1$ is transcendental over $K$ (otherwise its minimal polynomial would divide $P$ in $K(u)[Z]$ and primitivity would force degree zero in $u$). Irreducibility over $K(Z)$ now gives
\[
 [T:K(b_1)]=2(3d-2)h=(3d-2)2^d .
\]

\newpage
\subsection*{The critical value generates the entire field}
Let $\theta$ list all the parameters $a_i,b_i,c_j$ and put $B=\mathbb Q(\theta)$. They are algebraically independent over $L$ by the preceding argument. Thus $K(b_1)=LB$ and
\[
 [T:B]=(3d-2)2^d\,2^m.
\]
Every parameter derivation on $B$ extends uniquely to $T$ and preserves $B(F)$. Indeed, for the minimal polynomial $g$ of $F$ over $B$, its root $F$ has derivative $-(\partial g)(F)/g'(F)$, with $\partial g$ acting on coefficients. Separability makes the denominator nonzero.

When differentiating $F$, the coefficient of the derivative of $u$ vanishes by stationarity. The $\lambda_j$ have derivative zero. Consequently
\[
 \partial_{a_i} F=1/y_i,\qquad
 \partial_{b_i} F=u/y_i,\qquad
 \partial_{c_j} F=\lambda_j/y_1 .
\]
These identities recover all $y_i$, then $u$ and all $\lambda_j$ in $B(F)$. Therefore $B(F)=T$. This calculation is made before specialization.

\paragraph{Choosing rational data.}
At $a_i=1/d$, $b_i=c_j=0$, $F$ is strictly concave on $[-1/2,1/2]$ since $2u^2-r_i^2<0$. It has opposite derivative signs at the endpoints and $0<F<1$. These properties persist in a real open box by compactness. Choose a fixed integer $H$ large enough that intercepts $(H+4,H,H+4)$ give cap greater than 3 throughout a smaller bounded box. This is possible by boundedness of all row norms. The normalized gap is $4-F>3$ and the radius is $(4-\max F)/2$.

The monic minimal polynomial of $F$ over $B$ specializes irreducibly at rational points outside a thin set \cite[Prop.~3.3.5]{serre}. Such points occur in the box. Indeed Theorem~3.5.3 of the same reference, excluding the real place, gives a finite product of local open sets avoiding the thin set. Weak approximation on affine space meets these conditions and the real box together. Include coefficient poles among the exclusions. The polynomial identity holds at the real stationary point: after substituting the solved expression for $b_1$ and clearing denominators it is an identity modulo $y_i^2=Q_i$, since the squarefree monomials form a basis over $K(u)$. No $y_i$ vanishes there. Hence the maximum has the full degree, preserved by the affine change to the radius. This proves Theorem~\ref{all}.\hfill$\square$

\newpage
\section*{Checking the stationary degree}
\subsection*{A second count using poles}
We verify the generic count without using the sign-product polynomial. Retain $K,T,u,y_i$ from Section~\ref{general}. Regard $b_1$ as a function on the smooth projective curve of $T$ after extending $K$ to its algebraic closure. The cover remains irreducible because every nonempty product of the $Q_i$ has a simple zero. Extending constants thus preserves the degree of this map. In the formula
\[
 r_1^2 b_1=A_1 u-\sum_{i>1}(b_i r_i^2-A_i u)y_1^3/y_i^3
\]
there are just two sources of poles.

\paragraph{Finite poles.}
Above either root of $Q_i$ for $i>1$, the local coordinate is $y_i$. There are $2^{d-1}$ points, one for each selection of the other square roots, which are units there. The $i$th summand has pole order three since $b_i r_i^2-A_i u$ does not vanish. No other term has a pole there. Above the roots of $Q_1$ all terms are regular.

\paragraph{Infinity.}
In the coordinate $v=1/u$ the equations become $(v y_i)^2=1+r_i^2v^2$. They give $2^d$ distinct points at $v=0$. The coefficient of $v^{-1}$ in $r_1^2 b_1$ is $A_1$ plus a signed sum of the other $A_i$, nonzero at every such point. Each pole is simple. Thus the total pole order is
\[
 2(d-1)\,2^{d-1}\cdot3+2^d=(3d-2)2^d.
\]
This equals the map degree. For example, embed the finitely generated constant field in $\mathbb C$. Near a pole of order $e$, a local coordinate puts $1/b_1$ in the form $z^e$ by taking a holomorphic root of a unit. A sufficiently large generic value has exactly $e$ preimages there, and compactness keeps the remaining points away from that value. The generic fiber counts the embeddings of the separable function field extension.

\paragraph{Where the count can fail after specialization.}
A vanishing signed sum can eliminate a pole at infinity. Even with the expected pole order, the value can drop in degree. At $a_i=1/d$, $b_i=c_j=0$ the real maximum lies at $u=0$ and equals $\sum_i1/(d r_i)$, a rational number. This point is used only to locate the open box. Irreducible specialization within that box is essential.
\newpage
\section{Vanishing blocks and common projections}\label{singular}
We now drop the nonvanishing assumption. For fixed $p=p(t)$ let $U(p)$ be the product of the singleton directions and closed unit balls in \eqref{scores}. The choice of $u\in U(p)$ must serve all outside indices simultaneously. It may depend on $t,q$ and the data.

For an edge $a,b$ write $J=\{0,\ldots,N\}\setminus\{a,b\}$ and denote its previous vectors $c$ by $c_j$. Let $\lambda$ range over the probability simplex on $J$. We assume $N\ge2$ to avoid a vacuous test. Define
\[
 C_\lambda=\sum_{j\in J}\lambda_j c_j,\qquad
 H(\lambda)=\max_{u\in U(p)} C_\lambda^\top h(p,q,u).
\]
Dependence on the edge, $t$ and $q$ is implicit. The maximum adds $w_k(q)\norm{\sum_i(C_\lambda)_i v_{ik}}$ for each zero block in place of its projection term. In particular, for fixed $\lambda,t$, $H$ is affine in $q$ because the weights are nonnegative and each block direction is chosen independently.

\begin{thm}[Common projection criterion]\label{common}
The schedule is optimal for all means and all $q$ if and only if, on every edge at every $0<t<1$ and $q=0,1$, there exists one $u\in U(p)$ such that $c_j^\top h\ge0$ for all $j\in J$. Equivalently, $H(\lambda)\ge0$ for all $\lambda$ in each such test. If the common gaps have a uniform positive lower bound $g$ on an edge, \eqref{loss} holds up to and including its endpoints.
\end{thm}
\begin{proof}
For $0<t<1$, the direction $-C_\lambda$ is feasible for sufficiently small positive steps. At a zero block the one-sided derivative of the norm is the norm of the block increment. Differentiating the quotient in this direction therefore gives
\[
 D'_q(p;-C_\lambda)=-H(\lambda)/n_p .
\]
Optimality implies $H(\lambda)\ge0$. The compact convex sets and bilinear-affine payoff permit minimax interchange \cite{sion},
\[
 \min_{\lambda} H(\lambda)=
 \max_{u\in U(p)}\min_{j\in J} c_j^\top h(p,q,u).
\]
Thus the simultaneous certificate exists. Affinity of $H$ transfers the inequalities to every $q$. Apply \eqref{compare} with the common projection. At an endpoint take a sequence from the open edge. A convergent subsequence of projections exists by compactness, and its limit is admissible because the graph of the unit-direction correspondence is closed. The weak inequalities and any uniform margin pass to the limit.
\end{proof}
\newpage
\section{An exact radius and four endpoint signs}\label{four}
Let the schedule be optimal and set
\[
 B_\lambda=C_\lambda-\frac{s_p}{1+s_p^2}(C_\lambda^\top s)p,\qquad
 R_0=\inf_{ab,\,0<t<1,\,q\in\{0,1\},\,\lambda}
 \frac{H(\lambda)}{\norm{B_\lambda}_1}.
\]
The infimum accommodates changes in the set of zero blocks. Each off-edge coordinate of $B_\lambda$ equals $-\Delta\lambda_j$, so its norm is at least $\Delta$.

\begin{thm}[Radius with zero blocks]\label{zero}
In the sense of Theorem~\ref{radius}, the truncated radius is $\min(\tau,R_0)$, with zero allowed. For $0\le r<\tau$ the schedule remains optimal, allowing ties, throughout $\norm z_\infty\le r$ if and only if the common projection criterion holds at each open-edge point and $q=0,1$ for just the following four perturbations per edge:
\[
 z_j=r\ (j\in J),\qquad (z_a,z_b)\in\{-r,r\}^2 .
\]
A different common projection is allowed for each perturbation.
\end{thm}
\begin{proof}
Changing the intercepts adds $B_\lambda^\top z$ to every payoff in the maximum defining $H$. This term does not involve $u$. Its minimum over the box is $-r\norm{B_\lambda}_1$. Since the off-edge coefficients are nonpositive, one of the four displayed choices realizes that minimum for each $\lambda$. Applying Theorem~\ref{common} proves the closed-box statement.

For $\norm z_\infty<R_0$ the perturbed $H$ is at least $(R_0-\norm z_\infty)\Delta$ on each edge. Minimax gives a common strictly positive margin and hence uniqueness. If $R_0<r<\tau$, some test has ratio below $r$. Choose an intermediate perturbation magnitude and a minimizing sign pattern. Its directional derivative is positive, which disproves optimality. This argument needs no attainment of the infimum.
\end{proof}

At a fixed edge point and fixed perturbation the common test is a second-order cone feasibility problem. Its constraints are the unit balls for zero blocks and the affine score inequalities. The four signs reduce the perturbation search only. The edge parameter remains continuous. For smooth edges $H$ is linear in $\lambda$ and $\norm{B_\lambda}_1\le\sum_j\lambda_j\norm{B_j}_1$. Vertex tests therefore suffice and the infimum agrees with Theorem~\ref{radius} by continuity.
\newpage
\section{Two failure modes in four rows}\label{examples}
Take $x_i=i$ for $i=0,1,2,3$, zero slopes, and one scalar block of weight one with entries $(0,1,-1,0)$. Let
\[
 \beta=(3,3+A,3+B,3).
\]
The proposed chain is $0,3$. Its block vanishes everywhere and its payoff is 3. For any competing distribution the improvement is
\[
 A p_1+B p_2-|p_1-p_2|.
\]
After division by $p_1+p_2>0$ this is piecewise affine in the relative mass $p_1/(p_1+p_2)$, with one break at $1/2$. Its maximum is nonpositive precisely when
\begin{equation}
 A\le1,\qquad B\le1,\qquad A+B\le0. \label{scalar}
\end{equation}
All three tests can be realized by feasible directions at an interior edge point. Equivalently, the common projection must satisfy $u\in[-1,1]\cap[A,-B]$.

\paragraph{Separate choices can accept a bad policy.}
Set $A=B=1/2$. Testing each off-edge row alone gives strict losses. Yet the equal mixture of rows 1 and 2 at mean $3/2$ has payoff $7/2$. Their penalties cancel. The independent choices $u=1$ and $u=-1$ cannot be used together.

\paragraph{Fixing the projection at zero can reject a good policy.}
Set $A=1/2$ and $B=-3/4$. A zero projection fails the first inequality on scores, but $u=5/8$ gives strict gaps. Under a box of radius $r$, the two excesses relative to the perturbed endpoint chord increase by at most $2r$ each. Both maxima occur simultaneously when the endpoint errors are $-r$ and both interior errors are $r$. Thus for an optimal instance in this family the radius before truncation by $\tau$ is
\[
 \min\{(1-A)/2,(1-B)/2,-(A+B)/4\}.
\]
Here it equals $1/16$. Looking only at individual entrants would give $1/4$.

\paragraph{Exact regression test.}
The script \texttt{singular.py} takes $A,B\in\{-12,-11,\ldots,12\}/8$. Among 625 cases, 305 pass \eqref{scalar}. Separate choices accept 136 additional cases. A fixed zero rejects 136 valid cases. For every valid case the script compares the directional formula with all four sign tests at the critical radius and again $10^{-6}$ above it. These finite tests illustrate the proofs and do not replace the continuum argument.
\newpage
\section{A finite test for scalar blocks}\label{finite}
On one proposed edge each mixed block is affine in $t$. A block which vanishes at two distinct points vanishes identically there. Call such blocks persistent. Split the open edge at the isolated zeros of all other blocks. On each resulting open cell keep the persistent projections free and use the normalized directions for the other blocks.

\begin{thm}[Quadratic reduction]\label{quad}
Suppose all blocks are scalar. For a prescribed $0\le r<\tau$, robust optimality on the closed intercept box reduces to finitely many tests of quadratic polynomials on closed intervals. If the input data are rational and the schedule is nominally optimal, its truncated radius is rational or quadratic algebraic.
\end{thm}
\begin{proof}
Fix an edge, one cell, an endpoint of $q$ and one of the four patterns of Theorem~\ref{zero}. Write $z=r\sigma$. The nonpersistent projections are fixed signs. The intercept $T$ on the proposed edge is affine in $t$ for fixed $r$, with coefficients affine in $r$. The persistent projections do not affect $T$. Put $Y=T s_p/(1+s_p^2)$. The common score tests and the bounds on the persistent projections $u$ are linear inequalities of the form
\[
 M u + d + e r + f Y\ge0
\]
with constant coefficients. Eliminate $u$ by Fourier--Motzkin elimination. Each surviving inequality is $\alpha+\gamma r+\delta Y\ge0$. Clearing the positive denominator gives
\[
 P(t,r)=(\alpha+\gamma r)(1+s_p^2)+\delta\,T s_p\ge0 .
\]
This has degree at most two in $t$ and is affine in $r$. Use each cell's formula on its own closure. Necessity follows by continuity of the polynomial from within the cell. Conversely, the one-sided signs are admissible at a zero, and the remaining projections are feasible by elimination. Either side supplies a valid test at the split point. No agreement between the two choices is required.

Write $P=A(r)t^2+B(r)t+C(r)$. Check both endpoints, and also $4AC-B^2\ge0$ when $A>0$ and $-B/(2A)$ lies strictly inside. With rational data the cell boundaries are rational. All sign decisions involve polynomials of degree at most two in $r$, including the comparisons locating the vertex. Ignore identically zero polynomials. The signs are constant between consecutive real roots. Feasibility is nested as the box expands. Thus the threshold is a root, zero, or the rational positivity cap $\tau$. If the schedule fails already at zero error, the closed-box answer is negative for every $r\ge0$. For a nominally optimal schedule, Theorem~\ref{zero} identifies this threshold with the truncated radius.
\end{proof}
\newpage
\section{A mixed example with an interior obstruction}\label{mixed}
Use labels $0,1,2,3$ and the chain $0,3$. The two block weights are $1$ and $q/3$, respectively. The data are
\[
\begin{array}{c|rrrr}
 i&0&1&2&3\\\hline
 \beta_i&6&17/4&17/4&6\\
 s_i&0&0&1&2\\
 v_{i1}&0&1&-1&0\\
 v_{i2}&-1&-3/5&2/5&2
\end{array}
\]
The first block vanishes on the whole edge. The second vanishes at $t=1/3$. Here $m=3t$. Denote the endpoint errors by $z,w\in\{-r,r\}$ and use $+r$ on both interior rows. For the cell sign $\epsilon=\operatorname{sign}(3t-1)$ put
\begin{align*}
 T&=6+(1-t)z+tw-\epsilon q(t-1/3),\qquad Y=\frac{2tT}{1+4t^2},\\
 g_j&=\frac74-\frac{\epsilon q}{5}-r+\frac{(3-j)z+jw}{3},
 \qquad (d_1,d_2)=(2/3,1/3).
\end{align*}
Dividing the gap inequalities by 3 gives $g_1-d_1Y+u\ge0$ and $g_2-d_2Y-u\ge0$ with $|u|\le1$. Elimination yields
\begin{equation}
 g_1+1-d_1Y\ge0,\quad g_2+1-d_2Y\ge0,\quad g_1+g_2-Y\ge0. \label{joint}
\end{equation}
For $r=3/50$ all one-sided cell endpoint tests pass. The smallest cleared endpoint value is $77/450$. Yet for $q=1$ and $z=w=-r$ the last inequality on the right fails at $t=941/2016$, with cleared value $-20617/302400$. Testing only the isolated zero and the edge endpoints gives a false certificate.
\begin{center}\includegraphics[width=.97\linewidth]{mixed.pdf}\end{center}
\noindent\small\textbf{Figure 1.} Block values and the last inequality of \eqref{joint} multiplied by $1+4t^2$. The negative minimum occurs away from the zero of the crossing block. The plot illustrates the exact tests.\normalsize
\newpage
\section{The critical radius and a vector extension}
\begin{prop}\label{mixedradius}
For the data of Section~\ref{mixed}, the uniform radius is the unique root in $(0,3/50)$ of
\[
 (19/3-r)^2-(31/10-4r)(4(31/10-4r)+2)=0 .
\]
It lies strictly between $0.049543657067259$ and $0.049543657067260$.
\end{prop}
\begin{proof}
Throughout this range $0<T\le6.06$, $0\le Y\le3.03$ and $g_j\ge1.43$, so both individual constraints are strict. In the joint constraint the coefficients of $z,w$ are respectively $1-(1-t)2t/(1+4t^2)$ and $1-t\,2t/(1+4t^2)$, both positive. The worst choice is $z=w=-r$. For $q=0$ or on the left cell the joint margin is at least $3.5-4r-3.03>0$. The remaining cleared polynomial is
\[
 P=C-2(19/3-r)t+(4C+2)t^2,\qquad C=31/10-4r .
\]
Its vertex $(19/3-r)/(4C+2)$ stays inside $(1/3,1)$. The displayed discriminant divided by four (the left side of the stated equation) is strictly increasing on the range and changes sign between the two rational decimals. Hence this is the first failure threshold. Positivity is not limiting since $\tau>3$. The script \texttt{mixed.py} also minimizes all 48 polynomials directly on their respective cells.
\end{proof}

\subsection*{What survives for vector blocks}
For arbitrary block dimensions use the same splits. A nonpersistent affine vector approaching zero has a constant one-sided direction on that cell. All other normalized directions are continuous on its closure. For fixed signs and $q$, write the gap vector as $M u+b(t)$, where $u$ ranges over the product of persistent unit balls. The matrix $M$ is constant. Thus
\[
 F(t)=\max_u\min_j(Mu+b(t))_j,\qquad
 |F(t)-F(t')|\le\norm{b(t)-b(t')}_\infty .
\]
A certified lower bound at a midpoint exceeding the oscillation bound certifies the entire subinterval. A negative upper bound at a point proves failure. For rational data, interval bounds on the nonzero directions converge under subdivision, after replacing one-sided constant directions explicitly. With convergent pointwise bounds and uniform refinement this decides strict positive margins and strict failures. Zero margins can require separate analysis. The quadratic degree assertion is confined to the scalar case.
\newpage
\section{Exact decisions and ties for vector blocks}\label{decision}
There are two distinct questions at zero margin. Does the schedule still maximize the payoff? If so, is it still the only maximizer? A linear feasibility test resolves the second question at a given certified point, even when some blocks vanish.

\begin{prop}[Equality face]\label{face}
Fix $q,m$, a proposed $p\in P_m$ of positive payoff and an admissible projection $u$ such that $h^\top(r-p)\le0$ on $P_m$. The complete set of maximizers consists of the $r\in P_m$ satisfying
\begin{align*}
 h^\top(r-p)&=0,\qquad s_r=s_p,\\
 V_{rk}&=\alpha_k u_k,\quad \alpha_k\ge0 &&(w_k(q)>0,\ \norm{u_k}=1),\\
 V_{rk}&=0 &&(w_k(q)>0,\ \norm{u_k}<1).
\end{align*}
In particular, if $p$ is on a prescribed two-point edge, it is unique exactly when the maximum off-edge mass in this linear program is zero.
\end{prop}
\begin{proof}
A tie requires equality throughout \eqref{compare}. The denominator projection is tight precisely when $(1,s_r)$ is a positive multiple of $(1,s_p)$, hence when $s_r=s_p$. The numerator loses a sum of nonnegative weighted projection errors. Each positive-weight term is tight exactly under the stated ray or zero constraint, by equality in Cauchy--Schwarz. Conversely these equalities and the linear score equality give a tie. The mean fixes both weights if no mass lies outside the edge.
\end{proof}

\subsection*{A finite fallback for rational input}
For rational input in arbitrary finite dimensions the truncated radius is a real algebraic number. This follows directly from effective real quantifier elimination \cite{basu}. For each edge, universally quantify $t,q$, the box errors and a feasible competitor $r$. Represent each norm by a nonnegative variable whose square is its squared length. Cross-multiply the payoff inequality by the positive denominators. The resulting first-order formula over the reals defines the admissible box sizes. The cap $\tau$ is itself algebraic. The bounded feasible set is semialgebraic over the rationals, so its supremum is algebraic. For the uniqueness question replace the comparison by a strict one for $r\ne p$. This procedure decides exact boundary cases but gives no practical time bound here. Our numerical checks below use simpler certificates.
\newpage
\section{An exact boundary with two different uniqueness outcomes}
For $l_1=1,l_2=2$ and $B=6$, \eqref{planargap} gives
\[
 R=\frac{6-\sqrt2-\sqrt5}{2},\qquad
 1.174859230063557<R<1.174859230063558 .
\]
The radius satisfies the quartic equation $((6-2R)^2-7)^2-40=0$. The branch $6-2R>0$, $(6-2R)^2\ge7$ excludes extraneous roots. For $r=1.18$ both edge endpoints pass the gap test, but the midpoint fails. The script \texttt{planar.py} verifies strict positivity at $r=1.17$ using 66 accepted dyadic intervals. It bounds the derivative magnitude by $2S<8$ and checks the midpoint lower bound against eight times the half-width. At equality the algebraic formula replaces strict subdivision.

\paragraph{A tie.}
At $m=1$, write $p_h=((1-h)/2,h,(1-h)/2)$ for $0\le h\le1$. With errors $(-r,r,-r)$ the gain over $p_0$ is $2(r-R)h$. At $r=R$ the entire segment ties. All active block vectors are nonnegative multiples of the original directions.

\paragraph{A unique optimizer at the same threshold.}
Add a unit-weight planar block with rows $(1,0),(1,1),(1,0)$. The positivity cap remains above $R$. Its projection is identical on all rows, leaving \eqref{planargap} unchanged. For every feasible competitor of middle mass $h>0$, the loss from this extra block relative to the prescribed mixture is $\sqrt{1+h^2}-1>0$. Thus the optimizer is unique throughout the closed critical box, despite the zero gap at the midpoint. For $r=R+\epsilon$ with $0<\epsilon<1$, taking $h=\epsilon$ gives a strict gain since $\sqrt{1+h^2}-1\le h^2/2$. The two instances have the same radius and different equality faces, as predicted by Proposition~\ref{face}.

\paragraph{Adding both kinds of zero.}
One can append two scalar blocks of weight $1/4$ each to the last example. Use row lists $(-1,0,1)$ and $(0,1,0)$, and raise $\beta_1$ by $1/4$. The first block is fixed at $m-1$ on each mean slice and crosses zero at the critical mean. The second vanishes on the edge and costs exactly $h/4$, offset by the intercept change. All comparisons at a fixed mean and the critical radius are unchanged. The cap stays above $R$. This example combines rotating directions, an isolated zero and a persistent zero in one test.
\newpage
\section{A rational instance with ten labels}\label{data}
The supplementary file \texttt{rows.json} defines the instance. Labels are $x_i=i$, $0\le i\le9$. Each record consists of a name, integers $A_i>0,B_i,C_i$, and a common ordered list of blocks $(k,t_k,X_{ik},Y_{ik})$. We use
\[
 s_i=B_i/A_i,\quad\beta_i=C_i/A_i,\quad
 v_{ik}=(X_{ik},Y_{ik})/A_i,\quad
 w_k(q)=1-t_k+t_kq .
\]
Of 1,944 planar blocks, 1,186 have $t_k=1$ and the rest have $t_k=0$. The rows came from a search for Fourier inequalities. The original step amplitudes were $0.00625i$. Here they serve only as labels. The record of coefficients is the input to the theorem. Deriving the Fourier inequalities or establishing the hypotheses for an orbit is outside its scope.

\begin{prop}[Computer-assisted instance]\label{instance}
For all $0\le q\le1$ the unique optimizer schedule uses the chain $0,3,7,8,9$. The uniform intercept radius satisfies
\[
 \boxed{2.73303\cdot10^{-10}< R < 2.73317\cdot10^{-10}} .
\]
\end{prop}
\noindent The four edges and the lower bounds used in the proof are displayed below. The loss column bounds the multiplier of the off-edge mass in \eqref{loss}. The radius column uses \eqref{safe} on that edge only.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Mean interval & Loss $\times 10^9$ & Radius $\times 10^9$ & Limiting test $(j,q)$\\
\midrule
$[0,3]$ & 2.26370 & 1.154310 & $(2,1)$\\
$[3,7]$ & 1.14571 & 0.584224 & $(6,0)$\\
$[7,8]$ & 1.07194 & 0.273303 & $(9,1)$\\
$[8,9]$ & 1.07194 & 0.273303 & $(7,1)$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\includegraphics[width=.98\linewidth]{schedule.pdf}
\end{center}
\noindent\small\textbf{Figure 2.} Circled rows in A are the vertices certified by the projected scores. In B each pair of lines gives the weights on the two indicated indices. At a shared endpoint the two descriptions put unit mass on the same row. Panel A alone cannot certify panel B.\normalsize
\newpage
\section{Verification of Proposition~\ref{instance}}
\begin{proof}
The script \texttt{verify.py} checks the row dimensions, $0<s_i<1$, $\beta_i<1$ and $T_q(e_i)>0.3$ at both endpoints. The last inequality extends by concavity and affinity. Consequently $0\le y_p\le1/2$. Each pair of block vectors on a tested edge has nonzero determinant or positive inner product. Its segment avoids zero.

For a fixed test put $d_k=-\sum_i c_i v_{ik}$. The gap is bounded below by
\[
 c^\top\beta-\max(0,c^\top s/2)
 +\sum_k w_k(q)\min_{u\in U_k}\ip{u}{d_k},
\]
where $U_k$ is the shorter circular arc joining the two normalized block vectors. Positive rescaling by $A_i$ leaves these directions unchanged. The direction of any mixture lies on this arc. Its minimum projection is at an endpoint unless the antipode of $d_k$ lies on the arc, in which case the minimum is $-\norm{d_k}$. A zero $d_k$ contributes zero. Orient the endpoint vectors $u,v$ counterclockwise with $\det(u,v)>0$. The antipode test is $\det(u,d_k)\le0$ and $\det(d_k,v)\le0$. For coincident directions use just the endpoint.

The verifier clears denominators with $A_a A_b A_j$. For integer vectors $u,d$, the absolute scaled projection rounded down is
$\lfloor\sqrt{\lfloor 10^{72}(u^\top d)^2/(u^\top u)\rfloor}\rfloor$.
For negative projections it negates this integer and subtracts one. Norm upper bounds use an integer square root plus one. All comparisons use integers or fractions. The $4\cdot8\cdot2=64$ lower bounds give the table and the strict lower radius bound by \eqref{safe}.

For the upper bound use $q=1$, $m=8$, $p=e_8$, $r=(e_7+e_9)/2$. Lower $\beta_8$ by $z>0$ and raise $\beta_7,\beta_9$ by $z$. The two payoffs become equal at
\[
 z_*=\frac{D_1(p)-D_1(r)}{1/n_p+1/n_r}.
\]
The script encloses both payoffs and takes a lower bound on the denominator. This gives $z_*<2.73317\cdot10^{-10}$. Any slightly larger perturbation reverses their ordering, so $R\le z_*$. This completes the enclosure.
\end{proof}

\noindent\textbf{Reproduction.} Run \texttt{python3 verify.py} beside \texttt{rows.json} with Python 3.10 or later. The verifier needs only the standard library. Decimal diagnostics are for inspection. The rational checks precede the final pass message.

\newpage
\section{Interpretation and limits}
At $m=5$ the optimal mixture assigns equal weight to rows 3 and 7. It skips row 5 even though the singleton values increase strictly with the index. To check the latter statement for every $q$, the verifier compares adjacent directed intervals at 0 and 1 and uses affinity. Monotonicity of singleton values and membership in the optimal schedule answer different questions.

For the ten-row instance, the interval for $R$ has width less than $0.0052\%$ of its lower endpoint. Its upper witness involves only the last three rows. The lower bound checks every row against each proposed edge, including rows whose labels are outside the corresponding mean interval. This distinction matters because a small amount of such a row is feasible at every interior point of the edge, after adjusting both endpoint weights.

The certificate verifies a supplied chain. It does not promise that such a chain exists for arbitrary data, as the example in Section 1 illustrates. The arc test can also be conservative because its blockwise minima can occur at different weights. One can restrict the arcs to smaller parameter intervals without changing Theorem~\ref{radius}. For vanishing blocks, Theorems~\ref{common} and~\ref{zero} instead allow a common direction to be selected anew at each test.

\subsection*{Relation to robust optimality}
Hlad\'ik \cite{hladik} studies robust optimality under universal and existential quantifiers for interval linear programs. Here each perturbation may have its own projection, but all entrants must share it. The four-pattern reduction follows from the fixed signs of the off-edge coordinates after quotient differentiation. It uses the two prescribed positive weights and intercept-only uncertainty. We do not claim the same reduction for uncertain slopes, labels or block vectors.

The projections at zero blocks can adapt to the perturbation, as decisions can in adjustable robustness \cite{adjust}. For scalar blocks, eliminating those projections leaves a univariate quadratic on each cell. The degree bound uses the affine dependence of both the mixed slope and the cell intercept on the edge parameter. No bound on the number of inequalities produced by elimination is claimed.

\subsection*{Data and scope}
The large-instance claim concerns the ten records supplied as supplementary data. It does not optimize over the full search space that produced those records. An optional extraction script connects the file to the archived S117 computation. Readers can check the instance without that archive or the floating-point search. The figure uses the verified singleton values rounded downward to twenty decimal places.
\newpage
\appendix
\renewcommand{\thethm}{A\arabic{thm}}
\setcounter{thm}{0}
\renewcommand{\theHthm}{app.\arabic{thm}}
\noindent{\small\color{ink}\textbf{APPENDICES \quad / \quad EXPLICIT DEGREE CERTIFICATES}}\par
\section{Three rotating blocks with two profiles}\label{repeat}
Use labels $0,1,2$, outer edge $0,2$, zero slopes, unit weights and intercepts $(20,16,20)$. Take the following block entries:
\[
\begin{array}{c|ccc}
 &0&1&2\\\hline
1&(2,0)&(3/2,1/2)&(2,1)\\
2&(2,1)&(1,1/2)&(2,0)\\
3&(2,2)&(1,2)&(1,3)
\end{array}
\]
With $U=1-t$, $A=4+t^2$, $B=4+U^2$, the third mixture $(2-t,2+t)$ has squared length $2A$. Its endpoint average minus middle vector is $(1/2,1/2)$. It contributes $\sqrt2/\sqrt A$. Hence with $k=1+\sqrt2$,
\[
 F=k/\sqrt A+2/\sqrt B,\qquad R_{\rm tr}=(4-\max F)/2 .
\]
Indeed $F\le(k+2)/2<4$ and the cap is at least $16-2\sqrt5-\sqrt{10}>8$. Strict concavity and opposite endpoint derivative signs give a unique interior maximizer. There $k t B^{3/2}=2U A^{3/2}$. Writing $x=t^2 B^3$ and $y=4U^2 A^3$, we get
\[
 E=(3x-y)^2-8x^2=0,\qquad
 Y=F^2=\frac{y(UA+tB)^2}{x U^2 A^3}.
\]
The script \texttt{repeated.py} verifies irreducibility of $E$ of degree 16 modulo 37 by the sixteenth Frobenius identity and the eighth-iterate gcd test. In the resulting field, $Y^{37^8}-Y$ has constant coefficient 24 in the power basis. As all proper divisors of 16 divide 8, reduction of a primitive relation gives $\mathbb Q(Y)=\mathbb Q(t_*)$.

Modulo 71, $E$ retains degree, is squarefree and vanishes at 9, where $A$ is the nonsquare 14. If $A$ were a square in $\mathbb Q(t_*)$, write its root in the power basis with primitive integral numerator and common denominator. A denominator divisible by 71 would force every numerator coefficient to vanish modulo 71 by squarefreeness. Otherwise evaluation at 9 is impossible. Since $k=(y/x-3)/2+1$ belongs to the field, $Y$ is a nonzero square divided by $A$. The degree is therefore 32. A separate resultant calculation confirms the degree and rational bounds give
\[
 0.929059865402571<R_{\rm tr}<0.929059865402572 .
\]
\newpage
\section{Two planar blocks attaining degree sixteen}\label{sixteen}
Use labels $0,1,2$, edge $0,2$, zero slopes, unit weights and intercepts $(10,7,10)$. The block entries are
\[
\begin{array}{c|ccc}
 &0&1&2\\\hline
 v_{i1}&(2,0)&(3/2,1/2)&(2,1)\\
 v_{i2}&(2,1)&(1,1/2)&(2,0)
\end{array}
\]
Write $A=4+t^2$ and $B=4+(1-t)^2$. The endpoint average minus the middle vector is $(1/2,0)$ in the first block and $(1,0)$ in the second. Projecting gives the nominal gap divided by the label span as $3-F(t)$ with
\[
 F(t)=1/\sqrt A+2/\sqrt B,\qquad
 R=\tfrac12(3-\max_{[0,1]}F).
\]
Indeed the worst intercept shift reduces the normalized gap by $2r$. Here $F\le3/2$ and $\tau>4$, so positivity is not limiting. Each summand is strictly concave on this interval, since the sign of the second derivative of $(4+t^2)^{-1/2}$ is that of $2t^2-4$. The endpoint derivatives of $F$ have opposite signs. There is a unique maximizer $t_*$, characterized by
\[
 t B^{3/2}=2(1-t) A^{3/2}.
\]
All quantities are positive in the interior. At this point $f=t^2B^3-4(1-t)^2A^3=0$ and $F^2=N/D$ where $N=((1-t)A+tB)^2$, $D=(1-t)^2A^3$.

Let $P(X)=\sum_{i=0}^8 c_i X^{2i}$ with coefficients in ascending order
\[
\begin{split}
 (&5184,-246820,4480689,-12758420,2794422,\\
 &2779480,-456399,-335240,78608).
\end{split}
\]
The script \texttt{degree.py} checks $f\mid\sum_i c_iN^iD^{8-i}$ by integer division, so $P(F(t_*))=0$. Modulo 5 the polynomial retains degree 16 and $X^{5^8}\equiv-X\pmod P$. Thus a root in the algebraic closure of the residue field is fixed by the sixteenth Frobenius iterate and not by the eighth, since zero is not a root. Its orbit has length 16. This proves irreducibility modulo 5 and hence over the rationals. The invertible rational affine change to $R$ preserves degree. Rational bisection and integer square roots give
\[
 0.769566328442690<R<0.769566328442691 .
\]

\newpage
\section{Sharpness for two shapes at every block count}\label{lift}
We keep the two rotating blocks of Appendix~\ref{sixteen} and add planar blocks whose directions are constant on the proposed edge. Each new block must change the critical value without moving the critical point. It must also increase the degree of the value itself, not just that of an ambient field.

\begin{thm}[Exact maximum for two shapes]\label{two}
For every $n\ge2$, under the hypotheses of Theorem~\ref{upper} with $d=2$, the largest possible degree of the truncated radius is
\[
                         16\cdot 2^{n-2}=4\cdot 2^n .
\]
Three rows, zero slopes, unit weights and planar blocks suffice. The construction uses precisely two varying directions on its proposed edge.
\end{thm}

\subsection*{Choosing radicals relative to the initial field}
Let $\alpha=F(t_*)$ be the degree-16 value of Appendix~\ref{sixteen}, with irreducible polynomial $P\in\mathbb Z[X]$ there. Put $K=\mathbb Q(\alpha)$. Call a prime $p$ good if $P$ retains degree and is squarefree modulo $p$. Only finitely many primes are excluded, since the leading coefficient and discriminant are nonzero integers.

\paragraph{Reduction test.}
If a positive integer $D$ has odd valuation at a good prime $p$, then $D$ is not a square in $K$. Remove the even part of the valuation by dividing by a rational square, leaving valuation one. If the resulting integer $D'$ had a square root in $K$, write that root $g(\alpha)/b$ with $\deg g<16$, integral coefficients and no common divisor of $b$ and all coefficients. In the ring of rational numbers with denominators prime to $p$, the leading coefficient of $P$ is a unit. Polynomial division therefore gives
\[
                   g^2=b^2D'\pmod P
\]
over that ring. Reduction modulo $p$ forces $P\bmod p$ to divide $g\bmod p$ by squarefreeness. Thus all coefficients of $g$ are divisible by $p$, and $p$ does not divide $b$. Reducing the same identity modulo $p^2$ is impossible: the left side is zero and the right side is a nonzero constant. The quotient by $P$ preserves constants because its leading coefficient is a unit.

\newpage
\subsection*{Degree of the shifted value}
Choose $m=n-2$ positive integers $l_j$ such that $D_j=1+l_j^2$ are pairwise coprime and each has a good prime of odd valuation. For existence, take $l_j$ to be a positive multiple of every excluded prime and every earlier $D_i$. Then $D_j$ is coprime to them all and lies strictly between consecutive squares. The reduction test applies to every nonempty product of the $D_j$. Thus the square classes remain independent over $K$.

Write $L=\mathbb Q(\sqrt{D_1},\ldots,\sqrt{D_m})$. By the sign-change argument of Theorem~\ref{degree}, now over both ground fields,
\[
 [KL:K]=[L:\mathbb Q]=2^m,\qquad [KL:L]=16.
\]
In particular $P$ remains irreducible over $L$. For nonzero rational $c_j$, let $S=\sum_j c_j\sqrt{D_j}$. Its $2^m$ signed sums $S_\sigma$ are distinct. The degree-of-sums question is classical \cite{isaacs}. Here a direct translation argument suffices. For each embedding of $L$, its extensions give all 16 roots of $P(X-S_\sigma)$. These irreducible polynomials over $L$ have disjoint root sets: after monic normalization their coefficients of $X^{15}$ differ by $-16$ times the shift difference. Thus $\alpha+S$ itself has degree $16\cdot2^m$.

\begin{proof}[Proof of Theorem~\ref{two}]
Choose $c_j=1/(2^{j+1}(1+l_j))$ for $1\le j\le m$. Append one block per $j$ with entries
\[
 v_{0,j+2}=v_{2,j+2}=c_j(1,l_j),\qquad v_{1,j+2}=(0,0).
\]
Its endpoint mixture is constant and nonzero. The normalized support gap decreases by $c_j\sqrt{D_j}$ independently of $t$. Hence $d=2$ and the unique worst parameter remains $t_*$. Since $0\le S<1/2$ and $F\le3/2$, the nominal gap $3-F-S$ exceeds 1. The positivity cap falls by at most $S$ and remains above $7/2$. The worst box perturbation still costs $2r$, so the actual truncated radius is
\[
                       R_n=(3-\alpha-S)/2 .
\]
The preceding degree calculation is unchanged by this rational affine transformation. Theorem~\ref{upper} supplies the matching upper bound.
\end{proof}
\newpage
\section{Finite certificates and the scope of sharpness}\label{liftdata}
For a small explicit family, take the successive $l_j$ to be
\[
             2,\ 6,\ 10,\ 14,\ 16,\ 20,\ 24,\ 26 .
\]
The primes $D_j$ are $5,37,101,197,257,401,577,677$. The script \texttt{lift.py} checks primality, preservation of degree and $\gcd(P,P')=1$ modulo each prime. These checks replace the more rapidly growing existence construction. For example,
\[
 R_3=R_2-\sqrt{5}/24,\qquad R_4=R_3-\sqrt{37}/112 .
\]
The table uses the indicated prefixes. The last column is rounded down using rational bounds and integer square roots.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
Blocks $n$ & Added blocks & Degree & $R_n$ (lower bound)\\
\midrule
2&0&16&0.769566328442690\\
3&1&32&0.676396829380198\\
4&2&64&0.622086449645393\\
5&3&128&0.593535666630845\\
6&4&256&0.578915178247909\\
7&5&512&0.571547889855501\\
8&6&1024&0.567823004365452\\
9&7&2048&0.565946377467098\\
10&8&4096&0.565005288648286\\
\bottomrule
\end{tabular}
\end{center}
For the first three additions the verifier also forms the translated polynomial product $H(X-c_j\sqrt{D_j})H(X+c_j\sqrt{D_j})$ from the preceding polynomial $H$, clears denominators and removes content. It verifies a sign change across the enclosure of the shifted value. The degree proof uses the field argument, not numerical root separation. For larger prefixes the verifier avoids expanding the polynomials.

\paragraph{The constant-direction case.}
When $d=0$, the upper bound $2^n$ is also attainable. In Theorem~\ref{degree} set both endpoint entries equal to $d_k$ and keep the middle entries zero. With the same $B>S$, the cap is $B$ and the gap is $B-S$ everywhere. The radius $(B-S)/2$ retains degree $2^n$. Thus the maxima are determined for $d=0,1,2$. Theorem~\ref{all} also covers the case where every direction varies for $d=2$. We next treat three shapes.
\newpage
\section{Three varying directions and degree 56}\label{three}
\begin{thm}[Exact maximum for three shapes]\label{triple}
Under the hypotheses of Theorem~\ref{upper} with $d=3$ and $n\ge3$, the maximum degree of the truncated radius is $7\cdot2^n$. Three rows and planar blocks suffice. For $n=3$ all three directions vary.
\end{thm}
\paragraph{The instance.}
Keep the two blocks, labels, edge, slopes and weights of Appendix~\ref{sixteen}. Change the intercepts to $(20,16,20)$ and add a unit-weight block with entries
\[
 (3,0),\qquad (7/3,1/2),\qquad (3,1).
\]
With $A=4+t^2$, $B=4+(t-1)^2$ and $C=9+t^2$, the endpoint average minus the middle vector in the new block is $(2/3,0)$. Thus
\[
 F(t)=A^{-1/2}+2B^{-1/2}+2C^{-1/2},\qquad
 R=(4-\max F)/2 .
\]
All three quadratics are distinct and monic. Every mixture on the edge has nonzero blocks. The normalized gap is at least $4-13/6>0$, and the positivity cap exceeds $16-2\sqrt5-\sqrt{10}>8$. The cap therefore cannot bind. Each summand is strictly concave on $[0,1]$ and $F'(0)>0>F'(1)$. Write $t_*$ for the unique maximizer.

\paragraph{The parameter field.}
Put $(Q_1,Q_2,Q_3)=(A,B,C)$, $(u_1,u_2,u_3)=(t,2(t-1),2t)$ and $z_i=u_i/Q_i^{3/2}$. At $t_*$ we have $\sum_i z_i=0$. Write $(a,b,c)=(z_1^2,z_2^2,z_3^2)$. Then $t_*$ is a root of
\[
 E=(ABC)^6\big((a+b-c)^2-4ab\big)\in\mathbb Z[t].
\]
The leading term is $-15t^{28}$. Modulo 11 the verifier obtains
\[
 t^{11^{28}}\equiv t\pmod E,\qquad
 \gcd(E,t^{11^j}-t)=1\quad(j=4,14).
\]
Every irreducible factor has degree dividing 28, and every proper divisor of 28 divides 4 or 14. This proves irreducibility and $[K:\mathbb Q]=28$ for $K=\mathbb Q(t_*)$. Squaring only supplied a necessary equation. Strict concavity already selected the real parameter.

\newpage
\subsection*{The field generated by the radius}
At the stationary point, $2z_1 z_2=c-a-b$ and $2z_1 z_3=b-a-c$. Dividing by $2a$ recovers the signed ratios $z_j/z_1$. In particular, in $K$ we can evaluate
\[
 W=1+\frac{tB(c-a-b)}{2aA u_2}+
          \frac{tC(b-a-c)}{2aA u_3},\qquad Y=W^2/A .
\]
Since $F=\sum_i (1,2,2)_i Q_i z_i/u_i$, we have $W=\sqrt A F$ at $t_*$, so $Y=F(t_*)^2$. All divisions are valid there and in the degree-28 residue field modulo 11. In the power basis modulo $(11,E)$ the following coefficients of the reduced differences are nonzero:
\[
 [t^0](Y^{11^4}-Y)=6,\qquad [t^2](Y^{11^{14}}-Y)=2.
\]
Thus the reduction of $Y$ belongs to no proper subfield. The first 28 powers starting at 1 are independent over $\mathbb Q$ as well, since any primitive integral relation would survive reduction. Hence $\mathbb Q(Y)=K$.

Modulo 19, $E$ is squarefree and has the root 3, where $A(3)=13$ and $13^9\equiv-1$. If $A$ were a square in $K$, write a square root as $g(t_*)/b_0$ in primitive form with $\deg g<28$. If $19\mid b_0$, squarefreeness forces $g\equiv0$ modulo 19 as in Appendix~\ref{lift}. Otherwise reduction at $t=3$ would make 13 a square. Both are impossible. Since $W\ne0$, the identity $Y=W^2/A$ proves that $Y$ is not a square in $K$. Consequently
\[
 [\mathbb Q(F(t_*)):\mathbb Q]=2\cdot28=56 .
\]
The radius has the same degree. The script \texttt{three.py} also bounds the derivative by rational intervals and obtains
\[
 0.561595127609068<t_*<0.561595127609069,\;
 0.943263122048420<R<0.943263122048421 .
\]

\begin{proof}[Completion of Theorem~\ref{triple}]
Apply the construction of Appendix~\ref{lift} with $\alpha=F(t_*)$, its primitive minimal polynomial of degree 56, and $m=n-3$ additional constant blocks. The same reduction test applies with $\deg g<56$, and the monic translates now differ at degree 55. Hence $\alpha+S$ has degree $56\cdot2^m$. Since $S<1/2$, the gap stays positive and the cap remains above $15/2$. The radius $(4-\alpha-S)/2$ attains Theorem~\ref{upper}. For $n>3$ this argument uses constant directions in the added blocks.
\end{proof}

\newpage
\section{Four varying directions and degree 160}\label{fourprofiles}
\begin{thm}[Exact maximum for four shapes]\label{quadruple}
For $d=4$ and every $n\ge4$ under Theorem~\ref{upper}, the largest possible degree of the truncated radius is $10\cdot2^n$. With four blocks, three rows suffice and all four directions vary.
\end{thm}
\paragraph{A fourth planar block.}
Keep the labels, edge, slopes and three blocks of Appendix~\ref{three}. Use intercepts $(20,15,20)$ and add the unit-weight block
\[
 (3,1),\qquad (7/3,1/2),\qquad (3,0).
\]
Write $x=(t,t-1,t,t-1)$, $k=(1,2,2,2)$, and $Q_i=b_i^2+x_i^2$ with $b=(2,2,3,3)$. Each endpoint average minus the corresponding middle vector is $(k_i/b_i,0)$. Thus
\[
 F(t)=\sum_{i=1}^4 k_i/\sqrt{Q_i},\qquad R=(5-\max F)/2 .
\]
All four monic profiles are distinct, with no zero on the edge. Since $F\le17/6$, the gap is strictly positive. The cap is at least $15-2\sqrt5-2\sqrt{10}>4$. As before, strict concavity and opposite derivative signs at the endpoints give a unique interior maximum at $t_*$.

\paragraph{An equation of degree 80.}
Write $z_i=k_i x_i/Q_i^{3/2}$, $h_i=z_i^2$, $M=(\prod_i Q_i)^3$ and $a_i=Mh_i$. At the maximum $\sum_i z_i=0$. Equating $(z_1+z_2)^2$ and $(z_3+z_4)^2$ and squaring twice gives $E(t_*)=0$, where
\[
 B=(a_1+a_2-a_3-a_4)^2-4(a_1a_2+a_3a_4),\qquad
 E=B^2-64\prod_i a_i .
\]
Equivalently $B=2\sum_i a_i^2-(\sum_i a_i)^2$. Each $a_i$ has degree 20 with leading coefficient $k_i^2$, so $E$ has leading term $945t^{80}$. For $p=263$, the verifier \texttt{four.py} gives
\[
 t^{p^{80}}\equiv t\pmod E,\qquad
 \gcd(E,t^{p^j}-t)=1\quad(j=16,40)
\]
over $\mathbb F_p$. Every proper divisor of 80 divides 16 or 40. Thus $E$ is irreducible over $\mathbb Q$ and $K=\mathbb Q(t_*)$ has degree 80.

\newpage
\subsection*{Recovering the value from the stationary equation}
For $j=2,3,4$ let $k',l'$ denote the remaining two indices other than $1,j$. Put $\delta_j=(h_{k'}+h_{l'}-h_1-h_j)/2$. At $t_*$,
\[
 z_1 z_j-z_{k'} z_{l'}=\delta_j,\qquad
 P_j=z_1 z_j=\frac{h_1h_j-h_{k'}h_{l'}+\delta_j^2}{2\delta_j}.
\]
The second identity follows by subtracting the squares of the two products. All denominators below and above are units after reduction modulo $(263,E)$, as verified by explicit inversion. In particular they are nonzero in $K$. Define
\[
 W=1+\sum_{j=2}^4\frac{t Q_j P_j}{Q_1 x_j h_1},\qquad Y=W^2/Q_1 .
\]
Since $F=\sum_i Q_i z_i/x_i$, we have $W=\sqrt{Q_1}F$ and $Y=F(t_*)^2$. In the power basis modulo $(263,E)$ the constant coefficients of $Y^{p^j}-Y$ are 183 and 156 for $j=16,40$, respectively. As in Appendix~\ref{three}, this implies $\mathbb Q(Y)=K$.

Modulo 11, $E$ is squarefree and vanishes at 3. There $Q_1=2\bmod 11$ and $2^5=-1\bmod 11$. The primitive denominator argument of Appendix~\ref{three} therefore excludes a square root of $Q_1$ in $K$. Since $W\ne0$, adjoining $F(t_*)$ doubles the degree to 160. Rational bisection gives
\[
\begin{aligned}
 0.636304011673080&<t_*<0.636304011673081,\\
 1.112844297191814&<R<1.112844297191815 .
\end{aligned}
\]

\paragraph{A second elimination.}
View $E$ as a polynomial in the $a_i$ before substitution and put $G_i=\partial E/\partial a_i$. Substituting $a_i=w_i^2$ factors it into the eight signed sums $w_1\pm w_2\pm w_3\pm w_4$ by pairing signs. At $w_i=\sqrt M z_i$ just one factor vanishes, since two would force $E'(t_*)=0$. Differentiation gives $w_iG_i$ constant and nonzero across indices. Thus
\[
 Y=\frac{(\sum_i Q_i a_i G_i/x_i)^2}{M a_1 G_1^2}.
\]
The optional script \texttt{four\_direct.py} reduces this fraction to $N/D$, takes the resultant of $E$ and $N-X^2D$ in $t$ and checks its primitive part for irreducibility.

\begin{proof}[Completion of Theorem~\ref{quadruple}]
Apply Appendix~\ref{lift} to $\alpha=F(t_*)$ of degree 160 with $n-4$ constant blocks. The shifts differ at coefficient 159 of the monic translates. Since $S<1/2$, the gap stays positive and the cap exceeds $7/2$. The radius $(5-\alpha-S)/2$ has degree $160\cdot2^{n-4}$.
\end{proof}

\newpage
\section{An explicit five-profile certificate}\label{five}
Theorem~\ref{all} gives existence without a height bound. For $d=n=5$ the following data realize degree 416. Append to Appendix~\ref{fourprofiles} the unit-weight block
\[
 (4,0),\qquad(7/2,1/2),\qquad(4,1)
\]
and use intercepts $(30,24,30)$. Append $x_5=t$, $k_5=2$, $Q_5=16+t^2$ to the notation there. Now $F=\sum_i k_i/\sqrt{Q_i}\le10/3$, and the cap exceeds $24-2\sqrt5-2\sqrt{10}-\sqrt{17}>8$. Strict concavity and the endpoint signs give one interior maximizer. Thus $R=(6-\max F)/2$.

Use $M=(\prod Q_i)^3$ and $a_i=M k_i^2x_i^2/Q_i^3$. Write $H_4$ for the quartic in the four $a_i$ of Appendix~\ref{fourprofiles}. Define
\[
 E=\prod_{\pm} H_4(a_1,a_2,a_3,a_4+a_5\pm2\sqrt{a_4a_5}).
\]
This combines the last two signed terms and gives the product of 16 signed sums. The verifier \texttt{five.py} finds degree 208 and the following squarefree reductions of full degree:
\[
\begin{array}{c|l}
 p&\text{irreducible factor degrees}\\\hline
11&12,27,68,101\\
19&2,7,11,60,128\\
29&5,8,28,167
\end{array}
\]
The only common subset sums are 0 and 208, proving irreducibility. The gradient formula in Appendix~\ref{fourprofiles} applies unchanged to five terms by simplicity of the root. Modulo the degree-167 factor at 29, all denominators are invertible and $Y=F^2$ has representative of degree 166 with leading coefficient 8. Since 167 is prime, the residue has degree 167. A primitive relation shows $[\mathbb Q(Y):\mathbb Q]\ge167$. This degree divides 208, so it equals 208.

Modulo 41, $E$ retains degree and is squarefree with root 25, where $Q_1=14\bmod41$ is a nonsquare. As before $Q_1$ is nonsquare in $\mathbb Q(t_*)$. The gradient identity makes $Y$ a nonzero square divided by $M a_1=M^2 k_1^2 x_1^2/Q_1^3$, of square class $Q_1$. Thus the degree doubles to 416. Rational enclosures are
\[
\begin{aligned}
0.593764719350886&<t_*<0.593764719350887,\\
1.365745110146345&<R<1.365745110146346 .
\end{aligned}
\]

\newpage
\section*{Reproducibility record}
The eight core checks are supplemented by \texttt{five.py} and \texttt{repeated.py} (python-flint). The ten-row test uses integer square roots and directed rational bounds. The scalar examples use only rational comparisons. All eight core scripts run with Python 3.10 or later without external packages.
\begin{center}\begin{tabular}{@{}ll@{}}\toprule
File & Role\\\midrule
\texttt{rows.json} & Ten rational rows in the order of Figure 2\\
\texttt{verify.py} & Smooth instance and two-sided radius bounds\\
\texttt{singular.py} & Zero-block examples and four-pattern checks\\
\texttt{mixed.py} & Cell minima and quadratic threshold\\
\texttt{planar.py} & Subdivision and quartic branch checks\\
\texttt{degree.py} & Degree-16 polynomial and rational enclosure\\
\texttt{lift.py} & Eight extensions of the degree-16 instance\\
\texttt{three.py} & Degree-56 field and radius checks\\
\texttt{four.py} & Degree-160 field and radius checks\\
\texttt{repeated.py} & Three rotating blocks and degree 32\\
\texttt{five.py} & Degree-208 parameter and degree-416 radius\\
\texttt{resultant\_check.py} & Second elimination for degree 56\\
\texttt{four\_direct.py} & Second elimination for degree 160\\
\texttt{*.txt} & Reference diagnostics\\
\texttt{plot.py} & Optional regeneration of Figure 2\\
\bottomrule\end{tabular}\end{center}
\noindent The numerical computations certify a supplied schedule. They do not search the space of all possible schedules. The printed values are rounded for display. The checks in the scripts use rational thresholds.\par

\paragraph{Replaying the certificates.}
From the extracted directory run \texttt{bash replay.sh}. The script compares all twelve outputs with the supplied diagnostics. The four additional checks were tested with python-flint 0.9.0, and the three-profile resultant check also uses SymPy 1.14.0. Run with assertions enabled. The five-profile computation proves the value degree by field extensions. It does not expand a polynomial of degree 416.

\paragraph{A control for Appendix~\ref{repeat}.}
Replace the third block of the degree-32 example by twice the first block, including its middle entry. Its direction still varies and the counts remain $(n,d)=(3,2)$. Now $F=3/\sqrt A+2/\sqrt B$. Combining proportional contributions leaves only rational coefficients, so the proof of Theorem~\ref{upper} gives degree at most 16 for the interior value. The cap still exceeds 2 since all row norm sums are at most $4\sqrt5$. Thus the number of directions alone cannot guarantee equality for a given instance. The extra square class in the original example matters.

\paragraph{Scope of verification.}
Theorem~\ref{all} uses the sign action, differentiation over the parameter field and irreducible specialization. The scripts test concrete data. They do not certify these general arguments by enumeration.

\end{document}